\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{xcolor,tikz,booktabs}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{16476B}
\definecolor{rust}{HTML}{963F1E}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\newcommand{\PaperTitle}{Sharp Occupancy Bounds for Permutation Arrays and Tensor Families with a Common Block}
\newcommand{\VersionDate}{26 December 2026}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={YURI ODAGIRI},pdfsubject={Preprint}}
\title{\bfseries\fontsize{18.5}{22}\selectfont
Sharp Occupancy Bounds for Permutation Arrays\\
and Tensor Families with a Common Block}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace \VersionDate%
\enspace$\cdot$\enspace\href{https://doi.org/10.5281/zenodo.25648259}{doi:10.5281/zenodo.25648259}%
\enspace$\cdot$\enspace\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\FF}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\PG}{\mathcal P}
\newcommand{\CC}{\mathcal C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\ad}{\operatorname{adj}}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\lean}[1]{\texttt{\small #1}}
\allowdisplaybreaks[1]
\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
Let $t$ permutations of $q+1$ symbols, $q\ge2$, agree pairwise in at most
two places. Write the size of the union of their graphs as $q+1+h$.
For $t\ge2$ we prove
\[
 [q(q+1)-\mu](t-2)\le(q^3-q-2)(h-\mu),\qquad \mu=\max\{2,q-1\}.
\]
Equality holds precisely at $(h,t)=(\mu,2)$ and
$(q(q+1),q^3-q)$. Projectivities realize both endpoints over finite fields.

This bound gives a sharp stability theorem for noncentral tensor
families of rank diameter at most two over a finite field. Fix an
origin and require all nonsimple points relative to it to lie in
one prescribed $2\times2$ matrix block. We classify the largest
families and, when a further factor has dimension at least two,
the largest families contained in none of them. This gives the exact
threshold for containment in a unique maximizer. For three factors
of equal dimension $m\ge2$, the block maximum exceeds the size of
the two-column linear space exactly when $m=2$ or $(q,m)=(2,3)$.
All proofs are formalized in Lean~4.
\end{abstract}

\section{From tensor families to occupied cells}\label{sec:question}

We seek the largest noncentral tensor families of rank diameter at
most two over $\FF_q$ subject to a common block condition. Two counts
compete. In a completed family, each class of invertible matrices up
to scalar multiples adds $q-1$ points and may exclude simple
tensors. Each class defines a permutation recording the forbidden
pairs of directions. After the first class, every newly occupied
cell costs $B$ simple points. This cost depends on $q$ and the
dimensions and can be zero. How much can the graphs overlap? The answer determines
both the maximum size and the threshold for containment in a maximizer.

Let $I,J$ be sets of size $q+1$, where $q\ge2$ is an integer.
Represent a bijection $g:I\to J$ by marking the cells $(x,g(x))$
of a square board. Let $G$ be a nonempty set of such bijections,
any two distinct members agreeing in at most two places. Put
\[
 t=|G|,\qquad
 \Gamma(G)=\{(x,g(x)): x\in I,\ g\in G\},\qquad
 h=|\Gamma(G)|-(q+1),\qquad Q=q(q+1).
\]
Thus $h$ counts the cells used beyond the first permutation, whichever
one we choose first. A pair needs at least $\mu=\max\{2,q-1\}$
extra cells. Measuring from this starting point leads us to compare
$t-2$ with $h-\mu$.
Put $d=Q-\mu$ and $p=q^3-q-2$.

\begin{theorem}[At least two permutations]\label{thm:multiple}
If $t\ge2$, then $h\ge\mu$ and
\begin{equation}\label{eq:second}
                     d(t-2)\le p(h-\mu).
\end{equation}
Equality holds exactly at $(h,t)=(\mu,2)$ and $(Q,q^3-q)$.
When a field of order $q$ exists, projectivities of its projective
line realize both endpoints.
\end{theorem}

For a singleton, $h=0$. Including this case changes the first endpoint
and hence the line.

\begin{corollary}[All nonempty arrays]\label{thm:incidence}
For $t\ge1$,
\begin{equation}\label{eq:sharp}
              Q(t-1)\le (q^3-q-1)h.
\end{equation}
Equality holds exactly at $(h,t)=(0,1)$ and $(Q,q^3-q)$.
\end{corollary}

Both lines have attainable endpoints at every finite field order.
For $t\ge2$ and $h<Q$, the upper bound on $t$ in \eqref{eq:second}
is strictly smaller before rounding to integers. The minimum $h$ for
each intermediate $t$ is a separate question.

\subsection*{The common block condition}\label{sec:matrix}

Fix a finite field $\FF$ of
order $q$, two factors of dimensions $r,s\ge2$, and a finite list of
remaining factors of dimensions $n_i\ge1$, indexed by $i\in L$.
In each of the first two factors choose a basis and use the first
two vectors to specify planes $P$ and $P'$. In every remaining
factor fix the first basis vector $e_i$.
Writing $e=\bigotimes_{i\in L}e_i$, let
\[
 T=P\otimes P'\otimes\FF e,\qquad
 \Sigma=\{a\otimes b\otimes\textstyle\bigotimes_{i\in L}v_i\}.
\]
The simple tensors, including zero, form the cone $\Sigma$ as all the
vectors in its definition vary freely. When $L$ is empty, the empty
product is $1$ and the picture reduces to matrices,
\[
  \FF^r\otimes\FF^s \simeq \FF^{r\times s},\qquad
  \Sigma=\{ab\tr:a\in\FF^r,\ b\in\FF^s\}.
\]
Thus $\Sigma$ consists of the matrices of rank at most one and $T$
is the upper left $2\times2$ block. With further factors we tensor this block with $e$.

Fix an origin $D$ in the ambient tensor space. We study sets $S$ with
\begin{align}
 X-Y &\in \Sigma+\Sigma &&(X,Y\in S),\label{eq:diam}\\
 S &\not\subseteq Z+\Sigma &&\text{for every tensor } Z,\label{eq:nc}\\
 S-D &\subseteq \Sigma\cup T. &&\label{eq:block}
\end{align}
Condition \eqref{eq:diam} bounds the rank of every difference by two,
while noncentrality \eqref{eq:nc} excludes families covered by a
translate of the simple cone. Our focus is the case where the
nonsimple points relative to $D$ share a single block, as in
\eqref{eq:block}. We allow arbitrary sets, including nonlinear ones,
and $D$ may lie outside $S$. The origin and coordinates stay fixed
when we compare families for inclusion or uniqueness.

A nonsimple point of $S-D$ is an invertible matrix in $T$.
Such a matrix $M$ restricts which simple points can have a remaining
factor outside its fixed line. The forbidden pairs of directions $([x],[y])\in\PP(P)\times\PP(P')$
obey
\begin{equation}\label{eq:forbid}
                 y\tr\ad(M)x=0.
\end{equation}
They form the graph of a bijection $g_M$ between projective lines.
Two such matrices give the same bijection precisely when they are
nonzero scalar multiples. We call this bijection the \emph{label}
of the matrix.

For a nonempty set $G$ of these bijections, let $\CC(G)$ consist of
all invertible matrices $M$ in $T$ with $g_M\in G$, together with
every simple point whose difference from each such matrix belongs to
$\Sigma+\Sigma$. As we show in Sections~\ref{sec:geometry}
and~\ref{sec:completion}, completing $t$ labels contributes
$t(q-1)$ invertible points, while the $h$ extra cells exclude
$Bh$ simple points beyond those excluded by the first label, with
\[
                    B=\sum_{i\in L}(q^{n_i}-q).
\]
Write $\PG$ for the set of all labels. A singleton completion has
size $E$ and the full completion $\CC(\PG)$ has size $E-\Delta$, where
\begin{equation}\label{eq:E}
 E=(q+1)(q^r+q^s)-q^2(q+1)-1+QB,\qquad
 \Delta=Q\bigl(B-(q-1)^2\bigr)+(q-1).
\end{equation}

\begin{theorem}[Extremal families in a common block]\label{thm:single}
Under \eqref{eq:diam}--\eqref{eq:block}, if some $n_i\ge2$, then
$|S|\le E$. Equality holds precisely for the sets
\[
                    S=D+\CC(\{g\}),\qquad g\in\PG .
\]
Each such set satisfies all three conditions.
\end{theorem}

How large can a family be if it is contained in none of these
maximizers? This is a stability question of Hilton--Milner type.
For intersecting families of $k$-sets on more than $2k$ points,
$k\ge2$, Hilton and Milner \cite[p.~369, (3)]{Hilton} exclude
families contained in a star, that is, those with a common element.
Here the excluded containers are the singleton completions at the
given origin and in the given coordinates. The analogy concerns the
containment question. Our proof counts occupied cells.

\begin{theorem}[Sharp stability]\label{thm:threshold}
Assume \eqref{eq:diam}--\eqref{eq:block} and some $n_i\ge2$. The
largest size of a set contained in no maximizer of
Theorem~\ref{thm:single} is
\begin{equation}\label{eq:E2}
 E_2=E-\mu B+(q-1)=
 \begin{cases}
 E-2B+1 & q=2,\\
 E-(q-1)(B-1)&q\ge3 .
 \end{cases}
\end{equation}
The sets attaining $E_2$ under this restriction are precisely
$D+\CC(\{f,g\})$ for projectivities $f,g$ differing at exactly
$\mu$ inputs. Every set of size at least $E_2+1$ lies in a unique
maximizer, and this threshold is sharp for each fixed choice of
origin and coordinates.
\end{theorem}

\begin{theorem}[Only two factors of dimension greater than one]\label{thm:all}
Under \eqref{eq:diam}--\eqref{eq:block}, if all $n_i=1$ or $L$ is
empty, then $B=0$. The maximum is $E-\Delta$, and the unique
maximizer is $D+\CC(\PG)$.
\end{theorem}

The boundary $B=q(q-1)$ occurs, for example, with one remaining
factor of dimension two. The elementary bound $t-1\le qh$ would
allow the gain and cost to balance there. Corollary~\ref{thm:incidence}
rules out a tie, while Theorem~\ref{thm:multiple} identifies the
largest exceptions to containment.

\paragraph{Why study one block?}
The restriction singles out a class in which the possible simple
points can be recovered exactly from the nonsimple ones by recording
their labels. Its nonlinear maximizers can be larger than a natural
linear construction. For three factors of equal dimension $m\ge2$,
let the first two columns vary freely in one matrix slice, with all
other entries zero. This gives $q^{2m}$ points satisfying
\eqref{eq:diam} and \eqref{eq:nc}. The block maximum $E$ is larger
for every $q$ at $m=2$ and for $q=2$ at $m=3$. In every other
case the linear family is larger. In fact, even the smaller
$64$-point linear family at $(q,m)=(2,3)$ cannot satisfy
\eqref{eq:block} in any coordinates or at any origin, whereas
$E=71$. Section~\ref{sec:examples} separates this geometric
obstruction from the numerical comparison. The unrestricted
maximum remains outside our scope.

\paragraph{Related work.}
The classical projection bound for permutation arrays counts the
possible images of a fixed list of inputs. For the proof see
Ding, Fu, Kl\o ve and Wei \cite[Theorem~1, p.~978]{Ding}.
Here the Hamming distance is at least $q-1$, so it suffices to
specify three images. We choose the three inputs with the fewest
distinct outputs and account for the overlap of those output sets.
Bereg, Miller, Mojica, Morales and Sudborough
\cite[Theorem~1 and \S3, pp.~3 and~9]{Bereg} discuss the
classical maximum $q^3-q$ for a field of order $q$, realized by
$\mathrm{PGL}_2(q)$. Our inequalities relate the number of
permutations to the number of distinct position--symbol pairs
used, without any transitivity assumption.

Byrne and Cotardo \cite[\S1, p.~1]{Byrne} study linear tensor
codes and classes of anticodes spanned by simple tensors.
Here we impose a rank bound on every difference of an arbitrary set.
We then impose noncentrality and the block condition separately.

\paragraph{Proof outline.}
Section~\ref{sec:weights} proves both lines, and
Section~\ref{sec:projective} constructs their endpoints.
Sections~\ref{sec:geometry} and~\ref{sec:completion} identify and
count the possible tensor points. Section~\ref{sec:extremal} turns
both lines into deficit estimates and proves the tensor theorems.
Appendix~\ref{sec:appendix} gives a second proof of
\eqref{eq:sharp} via a weighted estimate at each individual cell.

\section{Counting with three prescribed images}\label{sec:weights}

Fix $f\in G$. Call a pair in $\Gamma(G)$ outside the graph of $f$
an \emph{extra cell}. For $g\ne f$, let $k(g)$ be its number of
agreements with $f$. It meets exactly $q+1-k(g)$ extra cells.

\begin{lemma}[Unweighted count]\label{lem:graph}
At most $q(q-1)$ members pass through a given cell.
If $t>1$, then $h\ge\max\{2,q-1\}$, and in all cases $t-1\le qh$.
In particular $h=0$ precisely for a singleton.
\end{lemma}
\begin{proof}
Once one image is fixed, specify the images of two further distinct
inputs. There are $q(q-1)$ choices and the three images determine
at most one member. A member $g$ other than $f$ uses at least $q-1$
extra cells. It uses at least two even if $q=2$, since $g(x)\ne f(x)$
forces another disagreement at $g^{-1}(f(x))$. Counting incidences gives
$(q-1)(t-1)\le q(q-1)h$. A singleton occupies exactly $q+1$ cells.
\end{proof}

\subsection{Choosing the least occupied columns}

Use inputs as columns and outputs as rows. A small support must
have columns with few available images. The next argument exploits
three such columns, even when their occupancies are unequal.

\begin{lemma}[Three columns]\label{lem:columns}
Suppose $q\ge3$ and $t\ge2$. For $x\in I$, put
$V_x=\{g(x):g\in G\}$.
Choose distinct $x,y,z$ at which the three smallest column sizes
$a\le b\le c$ occur, and put $j=|V_x\cap V_y|$. Then
\[
 q+1+h\ge a+b+(q-1)c,\qquad
 t\le abc,\qquad t\le(q-1)(ab-j).
\]
If $q=3$ and $a=b=c=2$, then $t\le6$.
\end{lemma}
\begin{proof}
The union has $\sum_{u\in I}|V_u|$ cells, and each of the $q-1$
columns other than $x,y$ has at least $c$ cells. The values at three
distinct inputs determine a member of $G$. At $x,y$ there are at most
$ab-j$ ordered pairs of distinct outputs. Each leaves at most $q-1$
choices at $z$. This last count applies to any two columns.
On four symbols, three sets of size two cannot be pairwise disjoint.
Choosing two that intersect gives $t\le 2(4-1)=6$.
\end{proof}

\begin{proposition}[Four or more symbols]\label{thm:second}
For $q\ge3$ and $t\ge2$,
\[
 (q^2+1)(t-2)\le(q^3-q-2)(h-q+1).
\]
Equality holds exactly when $(h,t)=(q-1,2)$ or
$(h,t)=(q(q+1),q^3-q)$.
\end{proposition}
\begin{proof}
The proposed line rises by $p=q^3-q-2$ over a horizontal distance
$d=q^2+1$. Its slope lies strictly between $q-1$ and $q$, since
$d(q-1)<p<dq$. Write $H=h-q+1$. For small second columns we
can use the smaller slope $q-1$. For larger columns it will matter
how many output pairs Lemma~\ref{lem:columns} excludes.

Suppose first that $b\le2$. We show $t-2\le(q-1)H$.
For $b=1$ we have $a=1$, so $t\le c$ and
$H\ge(q-1)(c-2)\ge t-2$.
For $b=2$ we have $H\ge a$. If $c\ge3$ then
$H\ge a+q-1\ge2a$ and $t\le 2a(q-1)$.
If $c=2$, then $t\le4a$, and $4a-2\le(q-1)a$ whenever
$a=1$ or $q\ge4$. In the remaining case $t\le6$, again giving
$t-2\le(q-1)a$. Thus $H\ge0$, and $d(q-1)<p$ shows that
$d(t-2)=pH$ requires $H=0$ and $t=2$.

Now let $b\ge3$. Since $c\ge b$ and $j\ge a+b-q-1$,
\[
 H\ge a+q(b-2),\qquad
 t\le(q-1)(ab+q+1-a-b).
\]
To see when equality can hold, retain the two differences
$b-a$ and $q+1-b$ in the expansion. Substitution gives
\[
\begin{aligned}
 pH-d(t-2)
 &\ge (b-a)\bigl[d(q-1)(b-1)-p\bigr]\\
 &\quad +(q+1-b)\bigl[d(q-1)(b-3)+4q\bigr].
\end{aligned}
\]
Both bracketed coefficients are positive, since
$(q-1)(b-1)\ge q$ and $p<dq$. For the gap to vanish we must have
$a=b=q+1$ and equality in the bound for $H$.
Hence $h=q(q+1)$ and $t=q^3-q$. Conversely, both stated
pairs give equality by substitution.
\end{proof}

\subsection{The three-symbol board}

\begin{lemma}[Three symbols]\label{lem:binary-line}
If $q=2$ and $t\ge2$, then $t\le h$. Equality holds exactly when
$(h,t)=(2,2)$ or $(6,6)$.
\end{lemma}
\begin{proof}
If no cell is shared, $3t\le3+h$, so $t<h$.
Otherwise take two graphs through a cell $(x,y)$. The images of two distinct inputs determine
a bijection on three symbols. Hence the graphs fill the opposite
$2\times2$ square, and no third graph passes through $(x,y)$.

Excluding $(x,y)$, let $a$ and $b$ count the occupied cells in its row
and column, respectively. Each remaining graph $g$ is determined by
the pair $(g(x),g^{-1}(y))$, since $g^{-1}(y)\ne x$. Thus
\[
 t\le 2+ab\le 2+a+b=h.
\]
For $a,b\in\{0,1,2\}$, $ab=a+b$ holds exactly
when $a=b=0$ or $a=b=2$. These give the two stated possibilities
for $t=h$, and the converse is immediate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:multiple}, apart from attainment]
Lemma~\ref{lem:graph} gives $h\ge\mu$. For $q\ge3$ we have
$\mu=q-1$ and $d=q^2+1$, so Proposition~\ref{thm:second} applies.
For $q=2$ we have $\mu=2$ and $d=p=4$. The result then reduces
to Lemma~\ref{lem:binary-line}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{thm:incidence}]
A singleton gives equality. For $t\ge2$, both lines pass through
the full endpoint. Their difference must therefore contain a factor
$Q-h$. With $K=(q^3-q-1)\mu-Q>0$ by $\mu\ge2$ and $q\ge2$, the identity
\[
 d\bigl((q^3-q-1)h-Q(t-1)\bigr)
 = Q\bigl(p(h-\mu)-d(t-2)\bigr)+K(Q-h)
\]
proves the inequality, since $h\le Q$ by the board size. It also
shows that the bound on $t$ is strictly smaller before rounding when $h<Q$.
Equality in \eqref{eq:sharp} requires $h=Q$ and equality in
\eqref{eq:second}, hence $t=q^3-q$. Conversely, these values give
equality. For $0<h\le Q$, the integer form of \eqref{eq:sharp}
is $t\le(q-1)h$, since $q^3-q=(q-1)Q$ and $0\le Q-h<Q$.
\end{proof}

\section{Projective lines and both endpoints}\label{sec:projective}

Write a point of a projective line as a column $x=(x_0,x_1)\tr$,
normalized to $(1,u)\tr$ or $(0,1)\tr$.
The latter point is denoted by $\infty$. For an invertible matrix
$M=\left(\begin{smallmatrix}a&b\\ c&d\end{smallmatrix}\right)$ put
\[
 C_M(x,y)=y\tr\ad(M)x
       =d x_0 y_0-b x_1 y_0-c x_0 y_1+a x_1 y_1.
\]

\begin{lemma}\label{lem:projectivities}\label{lem:project}
Over any field, $C_M(x,y)=0$ defines a bijection $g_M$ from the
first projective line to the second. Two such bijections coincide
if they agree at three distinct inputs. They coincide precisely
when the matrices differ by a nonzero scalar.
\end{lemma}
\begin{proof}
Set $u_M=b x_1-d x_0$ and $v_M=a x_1-c x_0$.
The determinant assumption prevents their simultaneous vanishing.
The equation $u_M y_0=v_M y_1$ therefore gives a unique $y$,
with homogeneous coordinates $(v_M,u_M)$, including $y=\infty$
when $v_M=0$. Transposition gives the inverse rule.

Agreement for $M,N$ at $x$ means that the homogeneous quadratic
$H=u_Mv_N-u_Nv_M$ vanishes at $x$. To include infinity and small
fields explicitly, write $[x,z]=x_0z_1-x_1z_0$. For distinct projective
points $u,v,w$ expansion gives
\begin{align*}
 [u,v][u,w][v,w]H(z)
   &= [v,w][z,v][z,w]H(u)\\
   &\quad-[u,w][z,u][z,w]H(v)+[u,v][z,u][z,v]H(w).
\end{align*}
All three brackets on the left are nonzero. Vanishing at $u,v,w$
gives agreement at every $z$.

For the last assertion take
$N=\left(\begin{smallmatrix}e&f\\ g&k\end{smallmatrix}\right)$.
Evaluating $H$ at $(1,0)\tr,(0,1)\tr,(1,1)\tr$ gives
\[
 dg-kc=0,\qquad be-fa=0,\qquad ka+fc-bg-de=0.
\]
Multiplying through by $ad-bc$ and using these equations gives
\[
            N=\frac{de-fc}{ad-bc}\,M.
\]
The scalar is nonzero by invertibility of $N$. Conversely a nonzero
scalar multiple gives the same equation for $y$.
\end{proof}

\begin{proposition}\label{thm:sharp}
Over $\FF$ of order $q$, the set $\PG$ of all $g_M$ has size
$q^3-q$ and occupies the whole board.
\end{proposition}
\begin{proof}
For $s,r\in\FF$, $\ell\in\FF^\times$, consider
\[
 \begin{pmatrix}1&s\\r&rs+\ell\end{pmatrix},
 \qquad
 \begin{pmatrix}0&-\ell\\1&s\end{pmatrix}.
\]
Both have determinant $\ell$. The first columns are normalized,
so proportional matrices on this list coincide. Their entries
then recover every parameter that occurs. This gives
$(q+1)q(q-1)$ distinct maps by Lemma~\ref{lem:projectivities}.
That lemma also supplies the agreement condition for $\PG$.
The upper bound from Corollary~\ref{thm:incidence} and $h\le Q$
forces equality and full coverage, proving attainment.
\end{proof}

\begin{proposition}[A closest pair]\label{prop:pair}
For every finite field of order $q$ there are two projectivities
differing at exactly $\mu$ inputs.
\end{proposition}
\begin{proof}
For $q\ge3$ take $\lambda\in\FF\setminus\{0,1\}$. The matrix
$\left(\begin{smallmatrix}0&-\lambda\\1&0\end{smallmatrix}\right)$
gives $u\mapsto\lambda u$ on the affine line and fixes infinity.
It agrees with the identity, obtained with parameter $1$, exactly
at $0$ and $\infty$.

For $q=2$ use the matrices
$\left(\begin{smallmatrix}0&-1\\1&c\end{smallmatrix}\right)$,
$c=0,1$. Over any field these fix infinity and act on the affine
line by $u\mapsto u+c$. They disagree at all $q$ finite points.
In both cases the union has $q+1+\mu$ cells, completing the
attainment assertion of Theorem~\ref{thm:multiple} together with
Proposition~\ref{thm:sharp}.
\end{proof}

\section{Which simple points fit beside a matrix?}\label{sec:geometry}

Work at the chosen origin in the given bases. The translation
and coordinate changes are treated in Section~\ref{sec:extremal}.
The arguments through Section~\ref{sec:completion} concerning
compatibility apply over any field. We use $\widehat M$ for the
tensor in $T$ with matrix $M$ and write $ab\tr$ for the outer
product of two columns. For $\det M=0$ the matrix factors as
$ab\tr$, including the zero case. Conversely, the designated
$2\times2$ minor of a simple tensor vanishes, so $\widehat M$
is nonsimple if $\det M\ne0$.

Call the entries with all remaining indices at their first coordinate
the \emph{base slice}. Index these coordinates by $0$ and write
$z_0$ for the tuple of zeros. The tensor $e$ has coefficient one at
$z_0$ and zero elsewhere. Define the following sets of simple points.

\begin{itemize}
\item The \emph{base set} consists of
$ab\tr\otimes e$ with $a\in P$ or $b\in P'$.
Here $a$ and $b$ belong to the respective full first two factors.
\item For $i\in L$, write $e[i:v]$ for the product obtained by
replacing $e_i$ by $v$. The points off the base slice that we will
use have the form
\begin{equation}\label{eq:leaf}
             xy\tr\otimes e[i:v],\qquad
             v\notin\FF e_i,\qquad x\in P,\quad y\in P',
\end{equation}
with $x,y$ normalized projective representatives.
\end{itemize}

\begin{theorem}[Compatibility]\label{lem:compatible}
Fix an invertible $M$. For a simple tensor $X$,
$\widehat M-X\in\Sigma+\Sigma$ if and only if $X$ is in the base
set or has form \eqref{eq:leaf} with $C_M(x,y)\ne0$.
\end{theorem}

There are two separate issues. Matrix minors restrict the support
of $X$. A second argument must decide whether two simple tensor
summands exist over the field. We give both steps.

\subsection{One factor may leave the prescribed subspaces}

The prescribed subspaces are $P,P'$ and the lines $\FF e_i$.
A nonzero tensor entry uses an outside coordinate in a factor if
its index is outside the coordinates of the prescribed subspace.

\begin{lemma}\label{lem:minor}
Suppose $X$ is simple and $\widehat M-X\in\Sigma+\Sigma$ with
$\det M\ne0$. In any cut placing the first factor on the left
and the second on the right, an entry of $X$ using an outside
coordinate on each side vanishes.
\end{lemma}
\begin{proof}
Group the remaining indices on their respective sides of the cut.
Use as the first two rows the distinguished coordinates of $P$
with all other row indices zero, and as the first two columns
the analogous coordinates of $P'$. Append the row and column of
the entry under consideration. In this submatrix $\widehat M$
has $M$ in the upper left and all other entries zero.
On the same rows and columns $X$ has the form $uv\tr$ by grouping
its factors. The determinant of the difference is
\[
 \det\left(\begin{pmatrix}M&0\\0&0\end{pmatrix}-uv\tr\right)
                      =-\det(M)\,u_3v_3 .
\]
Here $u_3,v_3$ refer to the appended indices. The determinant is
zero, since each of the two simple summands of the difference
gives an outer product. Thus $u_3v_3=0$.
\end{proof}

\begin{lemma}\label{lem:support}
Under the same hypotheses $X$ belongs to the base set or has form
\eqref{eq:leaf}.
\end{lemma}
\begin{proof}
If $X$ vanishes off the base slice then it is $ab\tr\otimes e$,
absorbing the coefficient at $z_0$ into $a$. If both $a$ and $b$
had a nonzero outside entry, their product would contradict
Lemma~\ref{lem:minor}. This also handles $X=0$.

Otherwise take a nonzero tensor entry at which some remaining
index $i$ is outside its distinguished line. No other remaining
index can be outside at any nonzero entry. Indeed, if another
entry uses an outside index $j\ne i$, exchange the factors on
one side of a cut separating $i$ and $j$, keeping the first two
factors on opposite sides. For a simple tensor the product of the
two entries is unchanged by this exchange. One of the new entries
uses both outside indices and vanishes by Lemma~\ref{lem:minor},
which is impossible.

Write $X=ab\tr\otimes w$ with $w$ a product on the remaining
factors. Since only $i$ can vary, $w=e[i:v]$ where $v$ is read
off by varying that index alone. This vector has a nonzero outside
coordinate. Placing $i$ opposite the first factor and then opposite
the second shows that $a\in P$ and $b\in P'$. In each application,
an outside coefficient would contradict Lemma~\ref{lem:minor}
by multiplying it with nonzero coefficients on the other axes.
Normalize $a,b$ and absorb the two scalars into $v$.
\end{proof}

\subsection{A rank-two test over the ground field}

\begin{lemma}\label{lem:slices}
Let $Y\in\Sigma+\Sigma$, and let $Y_z$ denote its matrix slice with
remaining coordinates fixed at $z$. If $Y_z\ne0$, there is
$\lambda\in\FF$ for which $Y_{z_0}-\lambda Y_z$ is an outer product,
possibly zero.
\end{lemma}
\begin{proof}
Write the slices as $Y_t=u(t)ab\tr+v(t)cd\tr$ using the two simple
summands. If $u(z)\ne0$, use $\lambda=u(z_0)/u(z)$.
Otherwise $v(z)\ne0$ and the analogous ratio eliminates the second
summand.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{lem:compatible}]
For $X=ab\tr\otimes e$ in the base set, $\widehat M-X$ has only
the base slice, supported on the first two rows or the first two
columns. Splitting along those rows or columns gives two simple
summands.

By Lemma~\ref{lem:support} the remaining possibility for a compatible
simple tensor is \eqref{eq:leaf}. Put $w=e[i:v]$ and
$Y=\widehat M-X$. Choose $z\ne z_0$ with $w(z)\ne0$.
Then $Y_z=-w(z)xy\tr\ne0$. By Lemma~\ref{lem:slices} the designated
block of $Y_{z_0}-\lambda Y_z$ has determinant zero. It is
$M-\ell xy\tr$ for $\ell=w(z_0)-\lambda w(z)$, and
\begin{equation}\label{eq:pencil}
          \det(M-\ell xy\tr)=\det M-\ell C_M(x,y).
\end{equation}
As $\det M\ne0$, this forces $C_M(x,y)\ne0$.

Conversely, when $C_M(x,y)\ne0$, take $\ell=\det M/C_M(x,y)$ and put $N=M-\ell xy\tr$.
Then
\begin{equation}\label{eq:split}
 \widehat M-X
 =\widehat N
       +xy\tr\otimes e[i:\ell e_i-v].
\end{equation}
The first summand is simple by \eqref{eq:pencil} and the second is
a product by construction. This proves the required tensor rank
bound directly.
\end{proof}

\section{Completion and its size}\label{sec:completion}

For a nonempty finite $G\subseteq\PG$, Theorem~\ref{lem:compatible}
gives three disjoint parts of $\CC(G)$, displayed in
Figure~\ref{fig:parts}. Its simple points are precisely the base
set and all points \eqref{eq:leaf} with $([x],[y])\notin\Gamma(G)$.
The third part consists of the invertible points with label in $G$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=0.7cm,font=\small]
 \node[anchor=east] at (3,3.8) {Part};
 \foreach \x/\txt in {4.25/{First},6.95/{Second},10.7/{Remaining factors}} {
   \node at (\x,3.8) {\txt};
 }
 \draw[ink] (0,3.25)--(13.05,3.25);
 \node[anchor=east] at (3,2.65) {Base};
 \node[anchor=east] at (3,1.30) {Off the base};
 \node[anchor=east] at (3,0) {Invertible};
 \draw[rounded corners=2pt,fill=ink!6,draw=ink] (3.25,2.19) rectangle (7.95,3.09);
 \node at (5.60,2.64) {$a\in P$ or $b\in P'$};
 \node at (10.7,2.64) {$e$};
 \draw[rounded corners=2pt,fill=ink!6,draw=ink] (3.25,.85) rectangle (7.95,1.75);
 \node at (5.60,1.30) {$([x],[y])\notin\Gamma(G)$};
 \draw[rounded corners=2pt,densely dashed,thick,draw=rust] (8.35,.85) rectangle (13.05,1.75);
 \node at (10.70,1.30) {$e[i:v]$, \ $v\notin\FF e_i$};
 \draw[rounded corners=2pt,fill=ink!6,draw=ink] (3.25,-.45) rectangle (7.95,.45);
 \node at (5.60,0) {$M\in\GL_2(\FF)$,\ $g_M\in G$};
 \node at (10.7,0) {$e$};
\end{tikzpicture}
\caption{The three parts of $\CC(G)$. Each row combines the entries
on the first two axes with those on all remaining axes. Only the
middle row allows a remaining factor to leave its fixed line.
Over a finite field there are $Q-h$ allowed pairs. The dashed
box contributes $B$ choices for each of them.}
\label{fig:parts}
\end{figure}

\begin{theorem}[Completion at fixed labels]\label{thm:completion}
The family $\CC(G)$ has rank diameter at most two, is noncentral,
and lies in $\Sigma\cup T$. Its set of labels on nonsimple points
is exactly $G$.
Over a finite field, if $S$ satisfies \eqref{eq:diam}--\eqref{eq:block}
at $D=0$, the labels of its nonsimple points form a nonempty set
$G(S)$. We have $S\subseteq\CC(G(S))$. Consequently $\CC(G)$
is the unique largest family with these conditions and label set $G$.
\end{theorem}
\begin{proof}
A difference of simple points is a sum of two simple tensors since
a minus sign can be absorbed into a factor. The difference of
two matrices in the block splits by columns. Mixed differences
are covered by Theorem~\ref{lem:compatible}. The block condition
follows from the definition. Every specified label occurs by
choosing its representing matrix, and only invertible matrices
contribute labels.

Suppose there is a center $Z$. The family contains zero and the
four matrix units in the block. Write $Z_*$ for the designated
$2\times2$ block of the base slice of $Z$. Simplicity of all
five differences forces
\[
              \det(-Z_*)=\det(E_{ij}-Z_*)=0
                   \qquad(i,j=1,2).
\]
Subtracting the first determinant from each of the others shows
that all four entries of $Z_*$ vanish. But the difference between
any invertible member and $Z$ would then have a nonzero minor.
This contradicts simplicity, proving noncentrality.

For the converse inclusion, $S$ must have a nonsimple point, since
otherwise zero is a center. Every nonsimple point is an invertible
matrix in $T$. Apply Theorem~\ref{lem:compatible} to one representative
in $S$ for each observed label. A simple point off the base must
avoid every corresponding graph. Since each graph depends only
on the label, it also avoids all graphs from the full scalar
classes. This proves the inclusion. Equal sizes in this inclusion
force equality of the finite sets.
\end{proof}

\subsection{Counting the three parts}

From here on, $\FF$ is finite of order $q$.

\begin{lemma}\label{lem:core}
The number of invertible points in $\CC(G)$ is $t(q-1)$.
\end{lemma}
\begin{proof}
Choose one invertible matrix per label and multiply each by every
nonzero scalar. The map from labels and scalars is bijective by
Lemma~\ref{lem:projectivities}, since a nonzero entry determines
the scalar for a fixed representative.
\end{proof}

\begin{lemma}\label{lem:base}
The base set has size
\[
              1+(q+1)(q^r-1)+(q+1)(q^s-q^2).
\]
\end{lemma}
\begin{proof}
Count zero separately. When $b\in P'$ and $ab\tr\ne0$, normalize
$b$ to a projective representative and let $a$ run through the
nonzero vectors in the first factor. When $b\notin P'$ and
$ab\tr\ne0$, normalize $a\in P$ instead, and allow all $b$ outside
$P'$. These lists are disjoint since the second one has a nonzero
entry outside the first two columns. In each list a nonzero row
or column determines the normalized direction. Evaluating at its
coordinate equal to one recovers the unrestricted vector.
\end{proof}

\begin{lemma}\label{lem:leaves}
The number of simple points off the base slice in $\CC(G)$ is $(Q-h)B$.
\end{lemma}
\begin{proof}
All choices in \eqref{eq:leaf} give distinct points.
A nonzero slice at a tuple different from $z_0$ identifies the
varying factor $i$, since that tuple can differ from $z_0$ only
at $i$. In the slice the normalized directions $x,y$ are determined
by a nonzero column and a nonzero row. Evaluating at the two
normalizing coordinates and varying the $i$th index recovers $v$.

For each $i$ there are $q^{n_i}-q$ choices of $v$. The number of
allowed pairs is $(q+1)^2-(q+1+h)=Q-h$. The choices of $i,v$
are independent of the allowed pair, giving the stated count.
\end{proof}

\begin{theorem}[Exact size]\label{thm:count}
For $t=|G|\ge1$ and $h=|\Gamma(G)|-(q+1)$,
\begin{equation}\label{eq:count}
              |\CC(G)|=E-Bh+(t-1)(q-1).
\end{equation}
\end{theorem}
\begin{proof}
The preceding three lemmas give
\[
 |\CC(G)|=1+(q+1)(q^r-1)+(q+1)(q^s-q^2)+(Q-h)B+t(q-1).
\]
Collecting terms gives \eqref{eq:count}.
\end{proof}

\begin{corollary}\label{cor:graph}\label{thm:optimal}
If $B\ge q(q-1)$, then
$|\CC(G)|\le E-(B-q(q-1))h\le E$.
For $B>q(q-1)$, equality with $E$ requires $t=1$.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:graph} to \eqref{eq:count}.
\end{proof}

\section{The deficit and the equality cases}\label{sec:extremal}

The unweighted argument has lost all information on $h$ at
$B=q(q-1)$. Corollary~\ref{thm:incidence} gives the line through
the two exact values at $G=\{g\}$ and $G=\PG$. It also determines
when a proper subfamily can lie on this line.

\begin{theorem}[Deficit bound]\label{thm:envelope}
For a family satisfying \eqref{eq:diam}--\eqref{eq:block}, let
$G=G(S-D)$, $h=|\Gamma(G)|-(q+1)$. Then
\begin{equation}\label{eq:envelope}
                  Q(E-|S|)\ge \Delta h.
\end{equation}
Equality holds precisely when $S=D+\CC(G)$ and either $|G|=1$
or $G=\PG$.
\end{theorem}
\begin{proof}
At the origin, first consider $\CC(G)$ itself. Rearranging
\eqref{eq:count} gives
\begin{align*}
 Q(E-|\CC(G)|)-\Delta h
        &=(q-1)\bigl((q^3-q-1)h-Q(t-1)\bigr).
\end{align*}
The right side is nonnegative by Corollary~\ref{thm:incidence}.
It vanishes precisely when $t=1$ or $t=q^3-q$.
By Proposition~\ref{thm:sharp} and $G\subseteq\PG$, the latter
case means $G=\PG$. Theorem~\ref{thm:completion} shows that replacing
$\CC(G)$ by $S-D$ can only increase the deficit, strictly so for
a proper subset. Translation preserves cardinality.
\end{proof}

\begin{lemma}\label{lem:dimensions}
If some $n_i\ge2$, then $B\ge q(q-1)$, strictly if some $n_i\ge3$.
If all remaining dimensions are one, including the empty case, then $B=0$.
For integer $B$, $\Delta$ is positive when $B\ge(q-1)^2$ and
negative when $B<(q-1)^2$.
\end{lemma}
\begin{proof}
Every summand of $B$ is nonnegative and one with $n_i\ge2$
contributes at least $q^2-q$, or at least $q^3-q$ if $n_i\ge3$.
A one-dimensional factor contributes
zero. In \eqref{eq:E}, if $B-(q-1)^2$ is negative, it is at most
$-1$ and $Q>q-1$. The other case gives $\Delta\ge q-1>0$.
\end{proof}

\begin{proposition}[Two possible endpoints]\label{thm:local}\label{thm:full}
Under \eqref{eq:diam}--\eqref{eq:block}, for $B\ge(q-1)^2$ the maximum is $E$ and equality requires a
completed singleton. For $B<(q-1)^2$ the maximum is $E-\Delta$
and equality requires the completion of all projectivities.
\end{proposition}
\begin{proof}
The variable $h$ ranges between $0$ and $Q$. For positive $\Delta$,
\eqref{eq:envelope} gives $|S|\le E$, with equality only for $h=0$
and a completed family. By Lemma~\ref{lem:graph}, $h=0$ is exactly
the singleton case. For negative $\Delta$,
$Q(E-|S|)\ge\Delta h\ge\Delta Q$. Equality with $|S|=E-\Delta$
requires $h=Q$ and equality in Theorem~\ref{thm:envelope}. This
excludes the singleton and forces the full family.
Both endpoint completions satisfy the hypotheses by
Theorem~\ref{thm:completion}. The singleton gives $E$ and the
full set of projectivities gives $E-\Delta$ by
Theorem~\ref{thm:count} and Proposition~\ref{thm:sharp}.
\end{proof}

\subsection{Stability outside the singleton completions}

For $G=G(S-D)$ as in Theorem~\ref{thm:envelope}, the following
equivalence identifies the families we must compare.
\begin{lemma}\label{lem:container}
Under \eqref{eq:diam}--\eqref{eq:block}, for $g\in\PG$,
\[
 S\subseteq D+\CC(\{g\})\quad\Longleftrightarrow\quad G=\{g\}.
\]
In particular such a container, when it exists, is unique.
\end{lemma}
\begin{proof}
Inclusion implies that every observed label belongs to $\{g\}$.
There is at least one by noncentrality. The converse follows by
applying Theorem~\ref{thm:completion} to $S-D$.
\end{proof}

\begin{theorem}[Deficit for two or more labels]\label{thm:multi-deficit}
Under \eqref{eq:diam}--\eqref{eq:block}, suppose $t=|G|\ge2$.
Across the horizontal distance $d$ between the two endpoints,
the cost is $dB$ and the gain is $(q-1)p$. Write
$\Lambda=dB-(q-1)p$ for the net loss. With $E_2=E-\mu B+(q-1)$, including
when $B=0$, we have
\begin{equation}\label{eq:multi-deficit}
                d(E_2-|S|)\ge\Lambda(h-\mu).
\end{equation}
Equality holds exactly when $S=D+\CC(G)$ and either
$(h,t)=(\mu,2)$ or $G=\PG$.
\end{theorem}
\begin{proof}
For the completion, \eqref{eq:count} gives
\[
 d(E_2-|\CC(G)|)-\Lambda(h-\mu)
   =(q-1)\bigl(p(h-\mu)-d(t-2)\bigr).
\]
Theorem~\ref{thm:multiple} bounds the right side and gives both
equality cases. A proper subset of the completion increases the
left side strictly since $d>0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:threshold}]
By Lemma~\ref{lem:container}, exclusion from all singleton
completions means $t\ge2$. We have $p<qd$ by the calculation
in Proposition~\ref{thm:second} for $q\ge3$ and by $p=d=4$ for $q=2$.
Thus $B\ge q(q-1)$ gives both $\Lambda>0$ and $\mu B>q-1$.
By \eqref{eq:multi-deficit} and $h\ge\mu$, we have $|S|\le E_2<E$.
Equality with $E_2$ requires $h=\mu$ and
equality in \eqref{eq:multi-deficit}. This excludes the full
endpoint because $\mu<Q$. We are left with the completion of
two labels differing at exactly $\mu$ inputs, and every such
completion works by Theorem~\ref{thm:completion} and
\eqref{eq:count}. Proposition~\ref{prop:pair} provides an example.
Hence a family with at least $E_2+1$ points has just one label
and its container is unique by Lemma~\ref{lem:container}. The example
shows that $E_2$ points do not suffice.
\end{proof}

The line for all nonempty arrays gives a sufficient condition on its own.

\begin{corollary}[Containment near the maximum]\label{cor:stability}
Under \eqref{eq:diam}--\eqref{eq:block}, if some $n_i\ge2$ and
\begin{equation}\label{eq:close}
                    Q(E-|S|)<\Delta\mu,
\end{equation}
then exactly one singleton
completion at the chosen origin and in the chosen coordinates contains $S$.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:dimensions}, $\Delta>0$. Equations
\eqref{eq:close} and \eqref{eq:envelope} imply $h<\max\{2,q-1\}$, so
Lemma~\ref{lem:graph} forces $G(S-D)=\{g\}$. The required inclusion
is Theorem~\ref{thm:completion}. Any other containing singleton
completion would have to contain the observed label $g$.
\end{proof}

\subsection{Origins and bases}

\begin{lemma}\label{lem:axes}\label{lem:transport}
The results hold after arbitrary independent invertible linear
changes on the factors and translation. More generally, let $A$
be any additive bijection of the tensor space with $A(\Sigma)=\Sigma$.
In \eqref{eq:block} replace $T$ by $A(T)$, and read every completion
in the conclusions as $D+A(\CC(G))$. Then the bounds and equality
criteria hold with labels read in the inverse coordinates.
\end{lemma}
\begin{proof}
On each factor an invertible linear transformation acts on the
vectors obtained by fixing all the other indices. For a product
tensor each such vector is a scalar multiple of the same factor.
Linearity replaces that factor by its image, and applying the
inverse reverses this step. These transformations are additive
bijections preserving the simple cone in both directions, as are
their finite compositions.

For any $A$ as stated, transport $S$ by the inverse of
$X\mapsto A(X)+D$. A difference becomes $A(X-Y)$ in the forward
coordinates. Additivity and preservation of the cone give the
equivalence of membership in $\Sigma+\Sigma$. Centers correspond
under the same bijection, and cardinalities agree.
The transported block condition is exactly the one at the origin.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:single} and~\ref{thm:all}]
Combine Lemma~\ref{lem:dimensions} and Proposition~\ref{thm:local}
in the coordinates of Lemma~\ref{lem:axes}.
\end{proof}

\subsection{Comparing dimensions}

\begin{corollary}\label{cor:no-tie}
The singleton size $E$ differs from $q^{2m}$ for every positive
integer $m$. For a fixed total
$H=(q^r-q)+(q^s-q)+B$, let $E_{r,s}$ denote the expression
\eqref{eq:E} with $B=H-(q^r-q)-(q^s-q)$. For $r\le u$ and $s\le v$,
\[
 E_{r,s}-E_{u,v}=(q^2-1)\bigl((q^u-q^r)+(q^v-q^s)\bigr)\ge0,
\]
with equality precisely when $r=u$ and $s=v$.
\end{corollary}
\begin{proof}
Modulo $q$, the expression for $E$ has residue $-1$ and $q^{2m}$
has residue zero. The difference formula follows by subtraction.
Both powers increase strictly with their exponents since $q\ge2$.
\end{proof}

\section{Comparing a nonlinear family and a linear space}\label{sec:examples}

We first illustrate sharp stability at the smallest boundary case.
We then compare the block maximum with a linear space in the same
ambient space. Two questions arise. Which construction is larger?
When can the linear space itself meet the block condition?

\subsection{Stability for three binary planes}

\begin{corollary}\label{cor:binary}
For three two-dimensional factors over the binary field, the maximum
in Theorem~\ref{thm:single} is $23$. Under
\eqref{eq:diam}--\eqref{eq:block}, every set of at least $21$ points
is contained in a unique singleton completion for the given block and
origin. The threshold is sharp. The completion using all projectivities
has only $16$ points.
\end{corollary}
\begin{proof}
Here $B=2=q(q-1)$, $Q=6$, $E=23$ and $\Delta=7$.
Theorem~\ref{thm:threshold} gives $E_2=23-4+1=20$ and the
threshold $21$. The translation pair of Proposition~\ref{prop:pair}
has $t=h=2$. Its $20$-point completion lies in no singleton
completion in these coordinates and at this origin. The full
endpoint gives $E-\Delta=16$.
\end{proof}

Figure~\ref{fig:binary} compares the bounds on the number of labels
and the size of the family as the number of extra cells increases.
The bound for at least two labels joins the example of size $20$ to the full
completion of size $16$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.83cm,y=0.54cm,font=\small,>=Stealth]
 \draw[->] (0,0)--(6.65,0) node[right] {$h$};
 \draw[->] (0,0)--(0,6.9) node[above] {$t$};
 \draw[black!45,densely dotted] (0,6)--(6,6)--(6,0);
 \draw[thick,dashed,ink] (0,1)--(6,6);
 \draw[very thick,rust] (2,2)--(6,6);
 \fill[ink] (0,1) circle (2pt) (6,6) circle (2pt);
 \node[left] at (0,1) {$1$};
 \node[left] at (0,6) {$6$};
 \node[below] at (0,0) {$0$};
 \node[below] at (6,0) {$6$};
 \draw[thick,fill=white] (2,2) circle (2.2pt) node[below left] {$(2,2)$};
 \node at (1.95,4.7) {$6(t-1)\le5h$};
 \node at (4,1.7) {$t\le h$};
 \begin{scope}[xshift=7.2cm]
   \draw[->] (0,0)--(6.65,0) node[right] {$h$};
   \draw[->] (0,0)--(0,6.9) node[above] {$|S|$};
   \draw[black!45,densely dotted] (0,1)--(6,1)--(6,0);
   \draw[thick,dashed,ink] (0,6)--(6,1);
   \draw[very thick,rust] (2,{1+20/7})--(6,1);
   \draw (0,{1+25/7})--(-.12,{1+25/7}) node[left] {$21$};
   \fill[rust] (0,6) circle (2pt) (6,1) circle (2pt);
   \node[left] at (0,6) {$23$};
   \node[left] at (0,1) {$16$};
   \node[below] at (0,0) {$0$};
   \node[below] at (6,0) {$6$};
   \draw[thick,fill=white] (2,{1+20/7}) circle (2.2pt) node[below left] {$(2,20)$};
   \node at (4,5.55) {$6(23-|S|)\ge7h$};
   \node at (1.85,1.85) {$|S|\le22-h$};
 \end{scope}
\end{tikzpicture}
\caption{Bounds for the binary $2\times2\times2$ case, with a truncated
vertical axis on the right. Dashed lines apply to all nonempty label
sets. Solid lines apply when there are at least two labels. Open
circles mark the two-label completion of size $20$. Each line is
attained at its endpoints only.}
\label{fig:binary}
\end{figure}

\subsection{Two constructions in the same space}

Over a finite field of order $q$, the nonlinearity of the
singleton completions persists under every change of coordinates
allowed in Lemma~\ref{lem:axes}.

\begin{proposition}\label{prop:affine}
For every nonempty proper subset $G\subsetneq\PG$, the family
$D+A(\CC(G))$ fails to be closed under $(X,Y,Z)\mapsto X+Y-Z$.
In particular, no singleton completion is an affine subspace.
\end{proposition}
\begin{proof}
Choose an invertible matrix whose label is missing. Splitting it
by columns writes it as a sum of two simple points in the base set.
Both points and zero belong to $\CC(G)$, but their sum has the
missing label and lies outside $\CC(G)$. Taking their images and
the image of zero under $X\mapsto D+A(X)$ gives the desired triple
by additivity. A singleton omits a label by Proposition~\ref{prop:pair}.
\end{proof}

For comparison let $V$ consist of the tensors with the first two
columns of the base slice free and all other entries zero.
In the square case, transposing the space in the proof of
\cite[Proposition~47, p.~13]{Ravagnani} with maximum rank two
gives this base slice.

\begin{proposition}\label{prop:linear}
For all dimensions as in Section~\ref{sec:question}, $V$ is a
noncentral linear space of rank diameter at most two and size
$q^{2r}$.
\end{proposition}
\begin{proof}
The two columns vary independently, and all linear combinations
are taken column by column. Every difference splits along the two
columns into a sum of two simple tensors. If $V$ had a center, its
designated $2\times2$ block $(z_{ij})$ would have to satisfy
\[
  H(a,b)=(a-z_{11})(b-z_{22})-z_{12}z_{21}=0
       \qquad(a,b\in\FF),
\]
by testing the diagonal matrices with entries $a,b$.
The alternating sum $H(1,1)-H(1,0)-H(0,1)+H(0,0)=1$
contradicts this.
\end{proof}

\begin{theorem}[Three equal dimensions]\label{thm:comparison}\label{prop:outside}
Suppose there are three factors, all of dimension $m\ge2$.
The maximum $E$ in Theorem~\ref{thm:single} and the size of $V$
satisfy
\[
 \begin{array}{lll}
 E>q^{2m} &\text{if}& m=2 \ \text{or}\ (q,m)=(2,3),\\
 E<q^{2m} &\text{if}& m\ge4 \ \text{or}\ (m=3\ \text{and}\ q\ge3).
 \end{array}
\]
\end{theorem}
\begin{proof}
Substituting $r=s=m$ and $B=q^m-q$ in \eqref{eq:E} gives
\[
             E=(q+1)(q+2)q^m-2q^2(q+1)-1 .
\]
For $m=2$ the difference $E-q^4=q^3-1$ is positive, and for
$(q,m)=(2,3)$ we obtain $71>64$. In every remaining case the
coefficient $(q+1)(q+2)$ is at most $q^m$. Indeed, it is at most
$q^3$ for $q\ge3$ and at most $q^4$ for $q\ge2$. The subtracted
terms give strict inequality.
\end{proof}

\subsection{A test independent of size}

When $|V|>E$, Theorem~\ref{thm:single} already excludes a common
block for $V$ in the three-factor setting above. The smaller
examples require a separate argument. The decisive feature is
whether we can vary a row while reserving two others for a
nonsingular minor.

\begin{theorem}\label{thm:support}
In the general dimensions of Section~\ref{sec:question},
$V-D\subseteq\Sigma\cup A(T)$ for some $D$ and some $A$ as in
Lemma~\ref{lem:axes} if and only if $r=2$.
\end{theorem}
\begin{proof}
For $r=2$, $V=T$ in the original coordinates. Suppose $r\ge3$
and such $A,D$ exist. Fix two distinct rows $i,j$. If $W\in V$
vanishes on both rows, choose $X\in V$ so that the first two
columns of $X-D$ on those rows form the identity matrix. We can
do this whatever the entries of $D$. In the base slice we have
\[
 (X-D)_{\{i,j\},\{1,2\}}
   =(X+W-D)_{\{i,j\},\{1,2\}}
   =\begin{pmatrix}1&0\\0&1\end{pmatrix}.
\]
The tensors $X-D$ and $X+W-D$ are therefore nonsimple. By
assumption they both belong to $A(T)$. Their
difference $W$ belongs to $A(T)$ by additivity.

Now split any member of $V$ into its first row, its second row
and the remaining rows. Each part vanishes on at least two rows.
Choosing the pair separately for each part, we conclude that all
three lie in $A(T)$. This gives $V\subseteq A(T)$,
contradicting $q^{2r}>q^4=|A(T)|$.
\end{proof}

Table~\ref{tab:sizes} separates the two comparisons over the binary
field. In dimension three the linear family is smaller and already
lies outside the common block condition. Neither comparison gives
an upper bound for arbitrary families satisfying only
\eqref{eq:diam} and \eqref{eq:nc}.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}crrc@{}}
\toprule
$m$ & $E$ & $|V|$ & Can $V$ satisfy \eqref{eq:block} in some coordinates?\\
\midrule
2 & 23 & 16 & Yes\\
3 & 71 & 64 & No\\
4 & 167 & 256 & No\\
\bottomrule
\end{tabular}
\caption{Three equal factors over $\mathbb F_2$. The last column
allows every origin and every map in Lemma~\ref{lem:axes}.}
\label{tab:sizes}
\end{table}

\section{Formal verification}\label{sec:lean}

In the namespace \lean{FiniteFieldTensorExtrema}, an array is a finite
set of bijections between two finite types. The inequalities use
$\ZZ$ to avoid truncation in expressions such as $E-Bh$.

For tensors, the first two axes use index types
\lean{Option (Option R)} and \lean{Option (Option C)}. The two
distinguished coordinates are \lean{none} and \lean{some none}.
Every remaining axis has indices of the form \lean{Option (U i)}
and distinguished coordinate \lean{none}. This representation
lets the unused parts of the axes be empty. A tensor is represented by a function
of the first index, the second index and the tuple of remaining
indices. When there are no remaining factors,
\lean{emptyMatrix} identifies the tensor with its base slice and
\lean{empty\_simple} identifies simple tensors with outer products.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Result & Selected Lean declarations\\
\midrule
Theorem~\ref{thm:multiple} &
 \lean{multiple\_line}, \lean{second\_line}, \lean{binary\_line}\\
Corollary~\ref{thm:incidence} &
 \lean{compare\_lines}, \lean{sharp\_graph}, \lean{graph\_ceiling}\\
Theorem~\ref{thm:threshold} &
 \lean{Chart.multiple\_max}, \lean{Chart.exact\_threshold}\\
Proposition~\ref{prop:pair} &
 \lean{minimum\_pair}, \lean{Chart.pair\_example}\\
Theorem~\ref{thm:multi-deficit} &
 \lean{Chart.multiple\_deficit}\\
Lemma~\ref{lem:weight} &
 \lean{Incidence.point\_bound}\\
Lemma~\ref{lem:projectivities}, Proposition~\ref{thm:sharp} &
 \lean{PLine.proj\_eq\_iff}, \lean{sharp\_example}\\
Theorem~\ref{lem:compatible} &
 \lean{single\_compatible}, \lean{compatible\_iff}, \lean{leaf\_two}\\
Theorem~\ref{thm:completion} &
 \lean{completion\_nc}, \lean{local\_cover}, \lean{fixed\_labels}\\
Theorem~\ref{thm:count} &
 \lean{count\_completion}\\
Theorem~\ref{thm:envelope}, Corollary~\ref{cor:stability} &
 \lean{Chart.deficit}, \lean{Chart.stability}\\
Theorems~\ref{thm:single} and~\ref{thm:all} &
 \lean{Chart.single\_case}, \lean{Chart.all\_case}, \lean{Chart.construction}\\
Corollary~\ref{cor:binary} &
 \lean{binary\_boundary}, \lean{binary\_twenty}\\
Propositions~\ref{prop:affine} and~\ref{prop:linear} &
 \lean{Chart.not\_affine}, \lean{column\_subspace}, \lean{linear\_example}\\
Theorem~\ref{thm:comparison} &
 \lean{three\_sign}, \lean{compare\_families}, \lean{equal\_binary}\\
Theorem~\ref{thm:support} &
 \lean{Chart.spare\_rows}, \lean{column\_support\_iff}\\
\bottomrule
\end{tabular}
\end{center}

The block condition is \lean{Chart.supported}. The project uses Lean~4.35.0 and Mathlib at commit
\lean{56a005855ea17e0b0958f73ec801ae140b0a1679}. Run \lean{lake build}
and \lean{lake env lean checks/Verify.lean} from the project root
to check the development and inspect types and axiom dependencies.
The proofs use no external enumeration or solver certificates.

The project repository is
\href{https://github.com/ixixi/finite-field-tensor-extrema}{\texttt{ixixi/finite-field-tensor-extrema}}.

\appendix
\section{A weighted bound at a single cell}\label{sec:appendix}

For an alternative proof of \eqref{eq:sharp}, we want every member
$g$ other than a reference permutation $f$ to contribute the same
amount. With $k$ agreements it uses $q+1-k$ cells off the graph
of $f$. Giving each such cell weight $W(k)$, we therefore ask for
\[
             (q+1-k)W(k)=(q-1)Q\qquad(k=0,1,2).
\]
The normalization gives integer weights. A quadratic interpolant
in the form adapted to counting is
\[
             W(k)=q(q-1)+(q-1)k+k(k-1).
\]
The last two terms count individual agreements and ordered pairs
of distinct agreements with their respective weights.

\enlargethispage{\baselineskip}
The estimate at one cell works for any bijection $f:I\to J$,
even if $f\notin G$. Let $k(g)$ count its agreements with $g$.
For $y\ne f(x)$ a graph through $(x,y)$ must disagree with $f$
at two inputs, leaving the $q-1$ possibilities in Figure~\ref{fig:cell}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.56cm,y=0.56cm,font=\small]
 \fill[ink!9] (0,0) rectangle (5,5);
 \fill[white] (1,0) rectangle (2,5);
 \fill[white] (3,0) rectangle (4,5);
 \foreach \i in {0,...,5} {\draw[thin,black!40] (\i,0)--(\i,5) (0,\i)--(5,\i);}
 \foreach \i in {0,1,2,3,4} {
    \draw[line width=1pt,ink] (\i+0.5,\i+0.5) circle (0.16);
 }
 \foreach \i in {1,3} {
    \draw[rust,line width=0.9pt] (\i+.25,\i+.25)--(\i+.75,\i+.75)
       (\i+.25,\i+.75)--(\i+.75,\i+.25);
 }
 \fill[rust] (1.5,3.5) circle (0.17);
 \draw[densely dashed,rust] (1.5,1.5)--(1.5,3.5)--(3.5,3.5);
 \node[below] at (1.5,0) {$x$};
 \node[below] at (3.5,0) {$f^{-1}(y)$};
 \node[left] at (0,3.5) {$y$};
 \begin{scope}[xshift=4cm]
   \draw[ink,line width=1pt] (0,4.25) circle (.16);
   \node[right] at (.45,4.25) {Cell of the reference permutation $f$};
   \fill[rust] (0,2.95) circle (.17);
   \node[right] at (.45,2.95) {Prescribed extra cell $(x,y)$};
   \draw[rust,line width=0.9pt] (-.22,1.43)--(.22,1.87) (-.22,1.87)--(.22,1.43);
   \node[right] at (.45,1.65) {Impossible agreement};
   \fill[ink!9] (-.3,.05) rectangle (.3,.65);
   \draw[ink!40] (-.3,.05) rectangle (.3,.65);
   \node[right] at (.45,.35) {Input still available for agreement};
 \end{scope}
\end{tikzpicture}
\caption{An illustrative five-symbol board, with inputs in columns.
A graph passing through the solid dot must miss both crossed cells
of $f$. In column $x$ its image is already fixed. In column
$f^{-1}(y)$ the image $y$ has already been used.}
\label{fig:cell}
\end{figure}

\begin{lemma}[Weight at a cell]\label{lem:weight}
For every cell $(x,y)$ with $y\ne f(x)$,
\begin{equation}\label{eq:cell}
              \sum_{g\in G:\ g(x)=y} W(k(g))
                   \le (q-1)(q^3-q-1).
\end{equation}
\end{lemma}
\begin{proof}
At this cell the constant term contributes at most $q^2(q-1)^2$
by Lemma~\ref{lem:graph}. Let $A=I\setminus\{x,f^{-1}(y)\}$.
For $z\in A$ write $G_z$ for those graphs through $(x,y)$
agreeing with $f$ at $z$. There are at most $q-1$ members of
$G_z$, by choosing the image of a third input.
Moreover
\[
 \sum_{g\in G_z}(k(g)-1)\le q-2.
\]
Indeed, every further match is at some $w\in A\setminus\{z\}$.
Each such $w$ fixes a third image and occurs at most once.
This counts ordered pairs of distinct agreements when summed over $z$.
Consequently the total weight is at most
\[
 q^2(q-1)^2+\sum_{z\in A}\bigl((q-1)^2+(q-2)\bigr)
       =(q-1)(q^3-q-1).\qedhere
\]
\end{proof}

\begin{proof}[A second proof of \eqref{eq:sharp}]
Now choose $f\in G$. Each $g\ne f$ agrees with $f$ in at most
two places, so its total contribution is
$(q+1-k(g))W(k(g))=(q-1)Q$. Summing \eqref{eq:cell} over the $h$
extra cells gives $(t-1)(q-1)Q\le h(q-1)(q^3-q-1)$, as required
after cancelling $q-1$.
\end{proof}

\paragraph{Acknowledgments and AI assistance.}
The author thanks the contributors to Lean and Mathlib.
OpenAI Codex (GPT-6.3 Astra) assisted with the mathematical
development, including the incidence bounds and the block test,
the Lean formalization, verification, literature searches, drafting,
internal review and preparation of the figures.


\begin{thebibliography}{9}
\small
\item[]\hspace*{-\leftmargin}\parbox[t]{\dimexpr\linewidth+\leftmargin\relax}{%
For works with an arXiv link, all numbered references are to the indicated arXiv version.}
\bibitem{Bereg}
S. Bereg, Z. Miller, L. G. Mojica, L. Morales and I. H. Sudborough,
\emph{New lower bounds for permutation arrays using contraction},
\href{https://doi.org/10.1007/s10623-019-00607-y}{Des. Codes Cryptogr.
\textbf{87} (2019), 2105--2128}.
\href{https://arxiv.org/abs/1804.03768v3}{arXiv:1804.03768v3}.

\bibitem{Byrne}
E. Byrne and G. Cotardo,
\emph{Tensor codes and their invariants},
\href{https://doi.org/10.1137/22M1487734}{SIAM J. Discrete Math.
\textbf{37} (2023), 1988--2015}.
\href{https://arxiv.org/abs/2112.08100v1}{arXiv:2112.08100v1}.

\bibitem{Ding}
C. Ding, F.-W. Fu, T. Kl\o ve and V. K.-W. Wei,
\emph{Constructions of permutation arrays},
\href{https://doi.org/10.1109/18.992812}{IEEE Trans. Inform. Theory
\textbf{48} (2002), 977--980}.

\bibitem{Hilton}
A. J. W. Hilton and E. C. Milner,
\emph{Some intersection theorems for systems of finite sets},
\href{https://doi.org/10.1093/qmath/18.1.369}{Quart. J. Math. Oxford
Ser. (2) \textbf{18} (1967), 369--384}.

\bibitem{Ravagnani}
A. Ravagnani, \emph{Rank-metric codes and their duality theory},
\href{https://doi.org/10.1007/s10623-015-0077-3}{Des. Codes Cryptogr.
\textbf{80} (2016), 197--216}.
\href{https://arxiv.org/abs/1410.1333v3}{arXiv:1410.1333v3}.
\end{thebibliography}
\end{document}